\documentclass[11pt,a4paper]{article}
\usepackage[margin=30mm,top=27mm,bottom=28mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,xcolor}
\definecolor{crossref}{HTML}{174879}
\definecolor{citecolor}{HTML}{006254}
\definecolor{urlcolor}{HTML}{703271}
\usepackage[colorlinks=true,linkcolor=crossref,citecolor=citecolor,urlcolor=urlcolor,
 pdftitle={A Counterexample to a Jacobi Determinant Conjecture of Sun},
 pdfauthor={Samuil Petkov}]{hyperref}
\newcommand{\F}{\mathbb F}

\newcommand{\one}{\mathbf 1}
\newcommand{\T}{^{\mathsf T}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\newtheorem*{result}{Theorem}
\begin{document}
\begin{center}
{\LARGE\bfseries A Counterexample to a Jacobi Determinant\\[3pt]
Conjecture of Sun\par}
\vspace{11pt}
{\large Samuil Petkov\par}
\vspace{3pt}
\'Ecole normale sup\'erieure, Universit\'e PSL, Paris, France\\
\href{mailto:samuil.petkov@ens.psl.eu}{samuil.petkov@ens.psl.eu}\\[4pt]
4 January 2027
\end{center}
\begin{abstract}
Sun conjectured that for \(n>69\) congruent to \(9\) modulo \(60\), the
determinant of the Jacobi symbols of \(i^2+5ij+5j^2\), with
\(2\le i,j\le n-2\), has a common prime factor with \(n\).
We give a counterexample at \(n=5469=3\cdot1823\).
We restore the three missing rows and columns, factor the resulting
matrix, and reduce the calculation to a determinant of order three
modulo each prime.
\end{abstract}
{\small\noindent\textit{2020 Mathematics Subject Classification.} Primary 11C20. Secondary 11A15, 15A15.\par}
\section{The conjecture}
Let \(p\) be an odd prime. The Legendre symbol \(\chi_p(a)\) is zero if
\(p\mid a\). Otherwise it is \(1\) if \(a\) is a square modulo \(p\) and
\(-1\) if it is not. For any odd integer \(n>1\), the Jacobi symbol
\(\chi_n(a)=(\frac{a}{n})\) is the product of these signs and zeros over
the prime factors of \(n\), counted with multiplicity. For instance,
\(\chi_{15}(2)=(-1)(-1)=1\), whereas \(\chi_{15}(6)=0\) since \(3\mid6\).
In general,
\[
  \chi_n(a)=0\quad\Longleftrightarrow\quad \gcd(a,n)>1.
\]
Sun uses the symbol twice. First, for \(n\ge5\), he forms the integer
determinant \cite[Eq.~(5.1)]{sun}
\[
  D_n=\{5,5\}_n=\det\bigl[\chi_n(i^2+5ij+5j^2)\bigr]_{2\le i,j\le n-2}.
\]
He then asks when \(\chi_n(D_n)\) vanishes. Conjecture~5.6(ii) of
\cite[p.~23]{sun} predicts vanishing for \(n\equiv11,19\pmod{20}\),
and also for \(n\equiv9\pmod{60}\) with \(n>69\). Li and Yan proved
the first two cases \cite[Theorem~1.1(f) and Remark~1.2]{liyan}.
The last clause fails.

\begin{result}
The determinant \(D_{5469}\) is coprime to \(5469\). Thus
\(\chi_{5469}(D_{5469})\ne0\).
\end{result}

Here \(5469=60\cdot91+9\), beyond the range \(n<2000\) tested in
\cite[Remark~5.6]{sun}. The matrix has \(5466\) rows. We begin by
adding three more. The indices \(2,\ldots,n-2\) omit precisely
\(0,1,-1\) modulo \(n\). Restoring these rows and the same three columns
lets us use the factorization \(5469=3\cdot1823\). We then account for
the deletions by taking a determinant of order three in the inverse.

Sun \cite[Eqs.~(1.21)--(1.22)]{sun19} studied the corresponding full
matrices. For primes congruent to \(13\) or \(17\) modulo \(20\),
Krachun, Petrov, Sun and Vsemirnov \cite[Theorem~1.4(ii)]{kpsv} proved
that the full determinant with coefficients \(5,5\) vanishes. Deleting
rows and columns can change this conclusion. For coefficients \(3,2\),
Zhang \cite{zhang} also exploits the relation between the truncated and
full matrices in the proof of Sun's Conjecture~5.1(ii),(iii).
\newpage
\section{The three missing residues}\label{sec:minor}
Put \(p=1823\). To check coprimality it suffices to show that \(D_{5469}\)
is nonzero modulo \(3\) and modulo \(p\). We do both computations together,
writing \(\F_q\) for the field of residues modulo the chosen prime \(q\).

For \(r=3,p,3p\), define \(A_r\) on all residues modulo \(r\) by
\((A_r)_{ij}=\chi_r(i^2+5ij+5j^2)\). The letters \(r\) and \(q\) play different roles.
We evaluate the symbol at modulus \(r\) and only then read its integer value
in \(\F_q\).

By the Chinese remainder theorem each residue modulo \(3p\) corresponds to
a unique pair of residues modulo \(3\) and \(p\). Label the rows and columns
by these pairs. Since \(\chi_{3p}=\chi_3\chi_p\), the entry at row \((i,k)\)
and column \((j,l)\) is \((A_3)_{ij}(A_p)_{kl}\). This is the defining rule
for the tensor product \cite[Lemma~2.4(ii)]{liyan}. Thus the full matrix
and the set of indices to delete are
\[
 A=A_3\otimes A_p,\qquad S=\{(0,0),(1,1),(-1,-1)\}.
\]
Suppose the two factors are invertible. Multiplying in each coordinate
gives \(B=A^{-1}=A_3^{-1}\otimes A_p^{-1}\).
Now move the three indices in \(S\) to the end of both matrices. The
upper left block \(A_{11}\) has determinant \(D_{5469}\), as the same
permutation was applied to the rows and columns. Since \(AB=I\),
\[
 A\begin{pmatrix} I&B_{12}\\ 0&B_{22}\end{pmatrix}
  =\begin{pmatrix} A_{11}&0\\A_{21}&I\end{pmatrix}.
\]
Taking determinants gives Jacobi's complementary minor identity
\cite[Eq.~(11)]{bs} in the form
\begin{equation}\label{eq:jac}
 D_{5469}=\det(A)\det(B_{22})\quad\text{in }\F_q.
\end{equation}
The complementary block \(B_{22}\) consists of the nine entries of \(B\) whose two indices belong to \(S\). We will need no other entries of \(B\).

\subsection*{Two local inverses}
At the prime \(3\), in the order \(0,1,-1\), direct multiplication gives
\[
 A_3=\begin{pmatrix}0&-1&-1\\1&-1&1\\1&1&-1\end{pmatrix},\qquad
 A_3^{-1}=\frac14\begin{pmatrix}0&2&2\\-2&-1&1\\-2&1&-1\end{pmatrix}.
\]
At \(p\), list zero first and then \(5^i\), with \(i\) modulo \(m=p-1=1822\).
Indeed \(1823\) and \(911\) are prime by trial division, \(m=2\cdot911\),
and \(5^{911}\equiv-1\), \(5^2\not\equiv1\pmod p\). Thus \(5\) has order \(m\)
and is a nonsquare.
For \(x=5^i,y=5^j\), the factor \(y^2\) in
\(x^2+5xy+5y^2=y^2((x/y)^2+5x/y+5)\) disappears under \(\chi_p\).
Hence the block indexed by nonzero residues is a circulant, a matrix constant along cyclic diagonals.
The entry in row \(i\) and column \(j\) depends only on \(i-j\) modulo \(m\). Set
\[
 a_i=\chi_p(5^{2i}+5\cdot5^i+5),\qquad C(a)_{ij}=a_{i-j},\qquad u=m^{-1}\in\F_q.
\]
Here \(m\) is invertible in both fields since \(m\equiv1\pmod3\) and
\(m\equiv-1\pmod p\). The scalar \(u\) will allow us to average the
coordinates of a vector in \(\F_q^m\).
\newpage
\section{Computing the inverse and the minor}

Write \(\one\) for the column of \(m\) ones. At \(x=0\) and \(y\ne0\)
we have \(\chi_p(5y^2)=-1\), whereas at \(y=0\) and \(x\ne0\) we have
\(\chi_p(x^2)=1\). These entries determine the first row and column of
\(A_p\). We look for an inverse \(B_p\) of the following form.
\[
 A_p=\begin{pmatrix}0&-\one\T\\ \one&C(a)\end{pmatrix},\qquad
 B_p=\begin{pmatrix}0&u\one\T\\-u\one&C(b)\end{pmatrix}.
\]
The unknowns are the \(m\) entries of the column \(b\).
The \((i,j)\) entry of \(C(a)C(b)\) is
\(\sum_k a_{i-k}b_{k-j}\), a cyclic convolution at \(t=i-j\)
(cf.~\cite[\S3.2]{gray}). Thus \(A_p B_p=I\) holds precisely when
\begin{equation}\label{eq:checks}
 \sum_i a_i=\sum_i b_i=0,\qquad
 \sum_i a_i b_{t-i}=\delta_{t0}-u\quad (0\le t<m),
\end{equation}
where all indices are taken modulo \(m\) and \(\delta_{t0}\) is \(1\) at zero and \(0\) elsewhere.

Why does the first sum vanish? Write \(f(x)=x^2+5x+5\).
For a given \(x\) there are \(1+\chi_p(f(x))\) solutions of
\(y^2=f(x)\) in \(\F_p\). Completing the square gives
\[
  (2x+5-2y)(2x+5+2y)=5.
\]
There are \(p-1\) pairs \((x,y)\), since any nonzero first factor
determines the second and then both \(x\) and \(y\). Thus
\(\sum_{x\in\F_p}\chi_p(f(x))=-1\). Omitting \(x=0\) removes
\(\chi_p(5)=-1\), leaving the required sum zero.

Hence \(C(a)\one=0\),
so we cannot invert that block on its own. The averaging matrix
\(E=u\one\one\T\) remedies this by acting as the identity on constant
vectors and as zero on vectors of sum zero. Indeed \(E^2=E\), and the
two zero sums in \eqref{eq:checks} give \(C(a)E=EC(b)=0\).
The remaining condition is \(C(a)C(b)=I-E\), or equivalently
\[
  (C(a)+E)(C(b)+E)=I.
\]
To find the entries of \(b\), represent a column \(v\) by the polynomial
\(v(X)=\sum_{i=0}^{m-1}v_iX^i\) modulo \(X^m-1\).
Since \(X^m=1\), terms with exponents differing by \(m\) contribute to the same coefficient. This is precisely cyclic convolution. The averaging column is
\(e(X)=u\sum_{i=0}^{m-1}X^i\), so we compute
\[
 b(X)=(a(X)+e(X))^{-1}-e(X)\pmod{X^m-1}
\]
by the extended Euclidean algorithm over \(\F_q\).
The program in Appendix~\ref{app} checks the answer directly against
\eqref{eq:checks} for each \(t\). This last step also verifies the existence
of the inverse, independently of how the candidate was found.

Here are the values needed for the minor. In \(\F_3\) we have \(u=1\)
and \((b_0,b_{911})=(1,0)\). In \(\F_{1823}\) we have \(u=-1\)
and \((b_0,b_{911})=(921,580)\). To see why two coefficients suffice,
recall that the residues \(1\) and \(-1\) have exponents \(0\) and \(911\).
Their two differences agree modulo \(1822\).
Put \(\alpha=b_0\) and \(\beta=b_{911}\).
By the definition of the tensor product, restricting its inverse to \(S\)
multiplies the corresponding entries of \(A_3^{-1}\) and \(B_p\).
In the order of Section~\ref{sec:minor} this gives
\[
  B_{22}=\begin{pmatrix}
  0&u/2&u/2\\
  u/2&-\alpha/4&\beta/4\\
  u/2&\beta/4&-\alpha/4
  \end{pmatrix},\qquad
  \det B_{22}=\frac{u^2}{8}(\alpha+\beta).
\]
Its determinant is \(2\) in \(\F_3\) and \(1327\) in \(\F_{1823}\).
We have constructed the inverse of \(A_{3p}\) in both fields.
Equation~\eqref{eq:jac} therefore shows that neither prime
divides \(D_{5469}\), proving the theorem.\hfill\(\square\)

\newpage
\section{How the formal proof checks the computation}
The appendix checks the \(1822\) sums in \eqref{eq:checks} one at a time.
In Lean, a proof assistant, we can check all of them with one integer product per field. Take the representatives
\(0,\dots,q-1\) of the coefficients. Encode each list of coefficients as the digits of one integer, a method called Kronecker substitution \cite[\S3.1]{harvey}. Set \(L=2^{34}\) and compute
\[
  Z = a(L)b(L)\bmod (L^m-1).
\]
Since \(L^m\equiv1\), the terms with exponents congruent modulo \(m\)
add in the same position. Each cyclic coefficient is at most
\(m(q-1)^2\le1822^3<L-1\). There is no carry, and the packed sum is
strictly below \(L^m-1\). Its digits are exactly the integer convolution,
which can now be reduced modulo \(q\).

The Lean~4 proof \cite{lean}, using Mathlib \cite{mathlib}, starts with
the integer matrix indexed by \(0\le i,j<5466\) and adds \(2\) to each
index. It verifies the character values, the packed products, and the
passage back to the original determinant. The final declaration
\texttt{Sun.sun\_5\_6\_ii} proves the congruence and size conditions and
the nonvanishing of the Jacobi symbol. The proof checks the supplied integers inside Lean. Neither the program
that produced them nor the independent Python calculation in
Appendix~\ref{app} enters the proof as an assumption.

\paragraph{Acknowledgement.}
AI assistants contributed to the search for the counterexample, the
computations, the Lean formalization and the writing of this note.
\newpage
\appendix
\section{A direct check in Python}\label{app}
This is the complete computation for \eqref{eq:checks}, in Python 3.8 or
later with assertions enabled. Lists store polynomial coefficients in
ascending degree. In the Euclidean algorithm, \(r\equiv vf\) and
\(s\equiv wf\) modulo \(X^m-1\). When \(s\) is a nonzero constant,
\(w/s\) is the inverse of \(f\). Euler's criterion gives \(a^{911}\equiv\chi_p(a)\pmod p\). We read \(p-1\) as \(-1\) \emph{before} reducing
modulo \(q\).
\begingroup\fontsize{9.5}{11}\selectfont
\begin{verbatim}
def trim(v):
    while v and v[-1] == 0:
        v.pop()
    return v

def subtract(v, w, c, k, q):
    v += [0] * (len(w) + k - len(v))
    for j, x in enumerate(w):
        v[j+k] = (v[j+k] - c*x) % q
    return trim(v)

def inverse(f, q):
    r, s = [q-1] + [0]*(len(f)-1) + [1], trim(f[:])
    v, w = [], [1]
    while len(s) > 1:
        while len(r) >= len(s):
            k = len(r) - len(s)
            c = r[-1] * pow(s[-1], -1, q) % q
            subtract(r, s, c, k, q)
            subtract(v, w, c, k, q)
        r, s, v, w = s, r, w, v
    assert len(s) == 1 and len(w) <= len(f)
    return [t*pow(s[0], -1, q) % q for t in w] + [0]*(len(f)-len(w))

p, m = 1823, 1822
for q in (3, p):
    u = pow(m, -1, q)
    a = []
    for i in range(m):
        x = pow(5, i, p)
        y = pow(x*x + 5*x + 5, 911, p)
        a.append((-1 if y == p-1 else y) % q)
    h = inverse([(x + u) % q for x in a], q)
    b = [(x - u) % q for x in h]
    assert sum(a) % q == sum(b) % q == 0
    for t in range(m):
        z = sum(a[i]*b[(t-i) % m] for i in range(m))
        assert (z + u - int(t == 0)) % q == 0
    d = u*u*(b[0]+b[911])*pow(8, -1, q) % q
    assert d != 0
    print(q, sum(a), sum(b), b[0], b[911], d)
\end{verbatim}
\endgroup
\noindent The columns give \(q\), the two integer coefficient sums,
\(b_0,b_{911}\) and \(\det B_{22}\bmod q\).
\begin{verbatim}
3     2733     1701       1    0       2
1823  1660753  1660753  921  580    1327
\end{verbatim}
\end{document}